\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Lop}{\mathcal L}
\title{Finite-frequency nonidentifiability of null spin memory with complete Bondi endpoint data}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\quad ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In the vacuum Bondi asymptotic constraint model, we construct two real smooth compact radiation histories with identical full-sky complex strain and news coefficients at any prescribed finite set of nonzero frequencies. Their complete angular mass-aspect histories and both full corrected angular-momentum aspects at nonradiative endpoints also coincide, yet their purely null spin memories are nonzero and opposite. The construction uses electric--magnetic overlap in a degree-two harmonic and subsequent disjoint magnetic pulses to cancel the actual nonlinear endpoint change. The positive news energy can be arbitrarily small. This is an exact finite-observation obstruction for the stated asymptotic equations, without asserting a global spacetime realization or stationary endpoints.
\end{abstract}

\section{Observation model}
Spin memory, the time integral of the magnetic shear potential, obeys an angular-momentum balance law with both an endpoint contribution and a flux contribution \cite{fn}. A finite set of nonzero-frequency observations need not determine this integral for general compact radiation. The mass and angular-momentum constraints, however, couple candidate radiation histories to additional observable data. We ask whether the ambiguity persists when the entire angular mass history and both corrected angular-momentum endpoint vectors are known. In particular, a construction based solely on an unobserved ordinary endpoint term is insufficient for this question.

Fix a calibrated retarded Bondi frame with round unit sphere metric $h_{AB}$, covariant derivative $D_A$, area tensor $\epsilon_{AB}$, and Laplacian $\Delta=D^A D_A$. All conventions below are those of Flanagan and Nichols \cite[eqs.~(11), (24), (41), (53), (57), (60)--(63)]{fn}, with $G=1$. The real trace-free shear $C_{AB}$ has decomposition
\begin{equation}
 C_{AB}=(D_A D_B-\tfrac12 h_{AB}\Delta)\Phi+
 \epsilon_{C(A}D_{B)}D^C\Psi ,
 \label{decomp}
\end{equation}
where $\Phi,\Psi$ have no $l=0,1$ components. News denotes $N_{AB}=\partial_u C_{AB}$, distinct from the angular-momentum aspect $N_A$. The exact leading-order vacuum asymptotic equations are
\begin{align}
 \dot m&=-\tfrac18 N_{AB}N^{AB}+\tfrac14D_A D_B N^{AB},\label{mass}\\
 \dot N_A&=D_A m+L_A(C)+Q_A(C,N),\label{angular}\\
 4L_A(C)&=D_BD_AD_C C^{BC}-\Delta D^C C_{CA},\nonumber\\
 Q_A(C,N)&=\tfrac14 D_B(N^{BC}C_{CA})+
                 \tfrac12(D_B N^{BC})C_{CA}.\nonumber
\end{align}
The corrected angular-momentum aspect used at nonradiative cuts is
\begin{equation}
 \widehat N_A=N_A-uD_A m-\tfrac1{16}D_A(C_{BC}C^{BC})
                 -\tfrac14 C_{AB}D_C C^{BC}.
 \label{corrected}
\end{equation}
In particular, correction terms are not independent measured sources.

The unknown shear is smooth in angle and time and compactly supported in a prescribed bounded open retarded-time interval $(a,b)$. The initial mass is a fixed constant $m_*>0$ and the initial angular aspect is zero. Integrate \eqref{mass}--\eqref{angular} from $u=a$; their solution is part of the data model. The observed quantities are:
\begin{itemize}
 \item the full complex strain and news Fourier coefficients at each of a fixed finite list of real frequencies $\omega_j\ne0$, over the entire sphere;
 \item the full function $m(u,\Omega)$;
 \item the complete vectors $\widehat N_A$ at the two nonradiative cuts $a,b$ (and the endpoint shears, zero here).
\end{itemize}
The complex strain is the usual fixed dyad projection of the real shear, so its Fourier transform is linear in $C$. Use $\widehat F(\omega)=\int e^{-i\omega u}F(u)\dd u$. The spin-memory potential and total news energy are respectively
\begin{equation}
 S(\Omega)=\int_a^b\Psi(u,\Omega)\dd u,\qquad
 E_{\mathrm{rad}}=\frac1{32\pi}\int_a^b\int_{S^2}N_{AB}N^{AB}\dd\Omega\,\dd u .
\end{equation}

The model is the displayed vacuum asymptotic constraint system, not a claim that arbitrary chosen shear extends to a global vacuum solution. Nonradiative means vanishing tensor news, not stationarity \cite[Sec.~II.3--4]{fn}. Stronger end or spatial-infinity conditions are not imposed.

\begin{theorem}\label{main}
For every prescribed finite frequency list above and every positive energy budget, there exist two radiation histories satisfying \eqref{decomp}--\eqref{angular}, with strictly positive pointwise mass and equal strictly positive news energy below the budget, having identical observations listed above. Their spin memories are nonzero and opposite, with a nonzero degree-two coefficient, and are purely null (the magnetic endpoint term is zero). Their shear and news may be made arbitrarily small in any prescribed finite smoothness norm.
\end{theorem}

Thus the obstruction is exact at zero observation error, even with the two full corrected endpoint vectors. We prove it by deriving the nonlinear cross flux, then imposing the endpoint constraint by additional realizable shear pulses rather than treating flux or endpoint aspect as a freely tunable datum.

\section{Real tensor modes and temporal nulls}
Let $Y_l=P_l(\cos\theta)$ for the unnormalized Legendre polynomial $P_l$. Define the global smooth tensors
\[
 E_l=(D_AD_B-\tfrac12h_{AB}\Delta)Y_l,\qquad
 M_l=\epsilon_{C(A}D_{B)}D^C Y_l .
\]
First set $E=E_2$, $M=M_2$. Use the oriented orthonormal frame $e_\theta,e_\phi$ with $e_\phi=(\sin\theta)^{-1}\partial_\phi$ away from the poles, $\epsilon_{\theta\phi}=1$. In this frame, with prime denoting $\theta$ derivative in this section,
\begin{equation}
 A=\tfrac12(Y_2''-\cot\theta\,Y_2')=\tfrac32\sin^2\theta,\quad
 E=\begin{pmatrix} A&0\\0&-A\end{pmatrix},\quad
 M=\begin{pmatrix}0&A\\A&0\end{pmatrix}.
 \label{tensor}
\end{equation}
The covariant scalar definitions extend them to the poles. Pointwise $E\cdot M=0$ and $|E|^2=|M|^2=2A^2$. The connection satisfies $\nabla_{e_\theta}e_i=0$ and $\nabla_{e_\phi}e_\theta=\cot\theta\,e_\phi$, $\nabla_{e_\phi}e_\phi=-\cot\theta\,e_\theta$. It follows by differentiating the two matrices in the rotating frame that
\begin{equation}
 \begin{gathered}\nabla_{e_\phi}E=2\cot\theta\,M,\quad
 \nabla_{e_\phi}M=-2\cot\theta\,E,\\
 \operatorname{div}E=(H,0),\quad
 \operatorname{div}M=(0,H),\quad H=A'+2\cot\theta\,A.\end{gathered}
 \label{connection}
\end{equation}

For general $M_l$, put $\lambda_l=l(l+1)$ and $V_A=\epsilon_{CA}D^C Y_l$. Then $M_l=D_{(A}V_{B)}$, $D^AV_A=0$, $\Delta V=(1-\lambda_l)V$, and its divergence is $W_A=(2-\lambda_l)V_A/2$ by the unit-sphere Ricci commutator. Consequently
\begin{equation}
 D_AD_B M_l^{AB}=0,\qquad
 L_A(M_l)=\frac{\lambda_l}4 W_A
         =\epsilon_{AB}D^B\Lop Y_l,\qquad
 \Lop=\tfrac18\Delta(\Delta+2).
 \label{linear}
\end{equation}
Here the expression for $L$ follows from $D_BD_AW^B=W_A$ since $W$ is divergence-free. In particular $\Lop$ has eigenvalues $3,45$ for $l=2,4$. An axisymmetric electric mode has no azimuthal $L$ component by reflection in $\phi$.

Choose three disjoint open subintervals of $(a,b)$. Let $\varphi$ be a nonnegative nonzero smooth compact bump inside the first. Removing repeated absolute frequencies, define the constant-coefficient differential operator
\[
 \mathcal P(\partial_u)=\prod_j(1+\omega_j^{-2}\partial_u^2).
\]
The product can be empty. Its Fourier multiplier is zero at every selected tag and one at zero. Let
\begin{equation}
 f=\partial_u\mathcal P(\partial_u)\varphi,\qquad
 g=\dot f,\qquad
 J=g\dot f-f\dot g,\qquad I=\int J\dd u=2\int\dot f^2\dd u>0 .
 \label{temporal}
\end{equation}
These real smooth compact profiles have zero Fourier coefficients at all tags and zero integrals. Indeed $\int\mathcal P\varphi=\int\varphi>0$ by integrations by parts, so $f$ cannot vanish identically, and neither can $\dot f$. The formula for $I$ follows from integration by parts. Time is expressed in fixed calibrated units.

On the first subinterval consider
\begin{equation}
 C^\pm=\rho(gE\pm fM),\qquad
 N^\pm=\rho(\dot g E\pm\dot f M), \qquad \rho>0.
 \label{overlap}
\end{equation}
The mass equation is identical for both choices by \eqref{linear} and pointwise orthogonality: $|N^\pm|^2=2\rho^2 A^2(\dot g^2+\dot f^2)$. The magnetic integral of the overlap alone vanishes, but its angular flux does not.

\section{The exact nonlinear cross flux}
In the convention of \cite[eq.~(53)]{fn}, put
\begin{align}
 64\pi\,\mathcal T_{uA}={}&3N_{AB}D_C C^{BC}
 -3C_{AB}D_C N^{BC}
 -D_B C_{AC}N^{BC}+D_B N_{AC}C^{BC}.
 \label{flux}
\end{align}
We compute for the plus sign of \eqref{overlap}. Reflection $\phi\mapsto-\phi$ takes $E$ to $E$, $M$ to $-M$, and reverses the azimuthal component. In \eqref{flux}, the azimuthal component of the first difference before multiplication by three is $2\rho^2 JAH$ by \eqref{tensor}--\eqref{connection}. For the second difference, the contraction with $B=\theta$ contributes $2\rho^2 JAA'$, while the contraction with $B=\phi$ contributes $-4\rho^2 J\cot\theta\,A^2$. To see the latter directly, the two components of $\nabla_{e_\phi}N_{\phi C}$ are $2\rho\cot\theta A(\dot g,\dot f)$, and those of $C^{\phi C}$ are $\rho A(f,-g)$; subtract the expression with $C,N$ interchanged. Thus
\begin{equation}
 64\pi\,\mathcal T_{u\phi}
 =\rho^2J(6AH+2AA'-4\cot\theta\,A^2)
 =8\rho^2J A(A'+\cot\theta\,A).
 \label{cross}
\end{equation}
The electric component vanishes: terms within either single tensor mode separately cancel, and the cross term is purely azimuthal by reflection. Components here are in the orthonormal frame.

We also check the flux against the original angular constraint, rather than prescribing it as an independent source. For the plus model,
\[
  (NC)_{BA}=\rho^2 A^2[(\dot g g+\dot f f)\operatorname{Id}-J\epsilon]_{BA}.
\]
Since metric and area form are parallel, the azimuthal component of its divergence is $-2\rho^2J AA'$. The other term of $Q$, namely $(\operatorname{div}N)^C C_{CA}/2$, has azimuthal component $-\rho^2J AH/2$. Therefore \eqref{angular} gives exactly
\begin{equation}
 Q(C^+,N^+)\big|_{\mathrm{mag}}
 =-\rho^2 J A(A'+\cot\theta\,A)e^\phi .
 \label{direct}
\end{equation}
Here $e^\phi$ is the orthonormal azimuthal covector. For the other model the sign is reversed. Equations \eqref{cross} and \eqref{direct} have the opposite signs required by the balance law; this calculation uses the nonlinear terms of the actual constraint.

The angular structure has no degree-one obstruction. In fact
\[
 A(A'+\cot\theta A)=\tfrac{27}{4}\sin^3\theta\cos\theta .
\]
Writing $x=\cos\theta$ and now using derivatives of polynomials in $x$,
\[
 x-x^3=\tfrac4{21}P'_2(x)-\tfrac2{35}P'_4(x).
\]
Since $\epsilon_{AB}D^B Y_l$ has azimuthal component $\sin\theta P'_l(x)$, define
\begin{equation}
 D_*=\tfrac97 Y_2-\tfrac{27}{70}Y_4,\qquad
 A(A'+\cot\theta A)e^\phi=\epsilon_{AB}D^B D_* .
 \label{harmonic}
\end{equation}
Thus the accumulated angular flux is
\begin{equation}
 8\pi\int\mathcal T_{uA}^\pm\dd u
     =\pm\rho^2 I\,\epsilon_{AB}D^B D_*
 \label{netflux}
\end{equation}
for the overlapping pulses. This is a nonzero genuine nonlinear flux with only $l=2,4$ magnetic components.

\section{Endpoint compensation and exact observations}
Since $\int f=0$, the net magnetic linear contribution of the first overlap is zero. The nonlinear magnetic endpoint increment from \eqref{direct} is $\mp\rho^2 I\epsilon D D_*$. It can be canceled by actual later radiation. Define
\begin{equation}
 S_*=\rho^2 I\Lop^{-1}D_*=
       \rho^2 I\left(\tfrac37 Y_2-\tfrac3{350}Y_4\right)
       =s_2Y_2+s_4Y_4 ,
 \label{target}
\end{equation}
where $\Lop^{-1}$ is on the $l\ge2$ subspace and the coefficients use the eigenvalues in \eqref{linear}. In each of the second and third subinterval choose a smooth real compact bump $\varphi_l$ with unit integral ($l=2,4$ respectively). Put $b_l=\mathcal P(\partial_u)\varphi_l$. It has unit integral and exact Fourier zeros at the same tags. Add respectively
\begin{equation}
 C^\pm_l=\pm s_l b_l M_l,\qquad N^\pm_l=\pm s_l\dot b_l M_l.
 \label{comp}
\end{equation}
The three subintervals are disjoint. Thus no quadratic pairs cross between them, and within either compensation pulse the flux \eqref{flux} is zero because news and shear are proportional to the same angular tensor. The original quadratic term is sign-even and proportional to $b_l\dot b_l$ (with a fixed angular vector), with zero integral. The linear magnetic contribution is $\pm s_l\epsilon D\Lop Y_l$ from \eqref{linear}. Consequently the entire net magnetic angular increment is
\[
 \Delta_{\rm end}N_A\big|_{\rm mag}
   =\pm\big[\epsilon_{AB}D^B\Lop S_*-\rho^2I\epsilon_{AB}D^B D_*\big]=0.
\]
This cancellation is exact and uses the actual shear, not adjustment of an endpoint integration constant. The total spin memory is $\pm S_*$.

We verify all other conditions. First, all scalar profiles of \eqref{overlap} and \eqref{comp} have exact Fourier zeros at the prescribed frequencies. Thus full complex strain and news coefficients coincide (both zero), with no restriction on angular coverage. Second, all quadratic news norms agree pointwise by disjoint supports and \eqref{tensor}. The common mass is exactly
\[
 m(u,\Omega)=m_*+\tfrac14 D_AD_B C_E^{AB}(u,\Omega)
                  -\tfrac18\int_{-\infty}^u |N(s,\Omega)|^2\dd s ,
 \qquad C_E=\rho gE.
\]
Every magnetic double divergence vanishes by \eqref{linear}. This proves equality of the entire angular mass history. For the fixed smooth shapes its electric shift is $O(\rho)$, and the cumulative energy term is $O(\rho^2+\rho^4)$ because $s_l=O(\rho^2)$. Choose $\rho>0$ sufficiently small that mass remains above $m_*/2$ pointwise. The news energy is exactly equal, strictly positive since the overlap is nonzero, and arbitrarily small as $\rho\to0$. The same scaling gives the stated finite smoothness caps. Constants may depend on the given menu.

Finally, integrate the true smooth vector equation \eqref{angular} from the common initial angular aspect zero. Both entire shear histories are related by the reflection $\phi\mapsto-\phi$, and the original equations are tensorial under this reflection. Their axisymmetric electric (meridional) angular aspect components are therefore identical throughout, while the magnetic (azimuthal) components are opposite. At the final cut the magnetic components vanish as just shown. The two original angular aspect vectors then coincide at both cuts. Corrections \eqref{corrected} involving shear vanish there and mass is common; the full corrected aspect vectors coincide as well. This completes the construction of the observations and both opposite memories.

To check the ordinary/null distinction, apply the source spin-memory identity \cite[eqs.~(60)--(63)]{fn} with $\operatorname{curl}V=\epsilon^{AC}D_CV_A$:
\[
 \Delta_{\rm end}\operatorname{curl}\widehat N
   =-8\pi\operatorname{curl}\int\mathcal T_u\dd u+\Delta\Lop S.
\]
The left side is zero in each model: initial angular aspect zero, final magnetic angular aspect zero, shear corrections zero, and the mass gradient in \eqref{corrected} has zero curl. Equation \eqref{netflux} is unchanged by \eqref{comp}; since $\operatorname{curl}(\epsilon D)=\Delta$, the right side equals $\mp\rho^2 I\Delta D_*\pm\Delta\Lop S_*=0$. Both terms have been derived from actual radiation. Inversion on $l\ge2$ shows that $\pm S_*$ are precisely the null contributions, with ordinary contribution zero. This proves Theorem~\ref{main}.

\section{Inverse consequence and boundaries of the result}
\begin{corollary}
For each fixed finite menu, even with exact data the worst-case absolute error for the degree-two coefficient of $S$ is bounded below by a positive constant on the specified model. The same assertion holds for randomized estimators in expected absolute error.
\end{corollary}
\begin{proof}
The common observation has two possible targets $\pm s_2$, where $s_2=3\rho^2I/7>0$. Every estimator output $t$ satisfies $|t-s_2|+|t+s_2|\ge2s_2$. For randomized outputs the common input induces the same output law, so integration proves the expected-error statement.
\end{proof}

If the final angular aspect is not observed, an even simpler obstruction is a single pure magnetic pulse $\pm\rho\,(\mathcal P\varphi)M_l$. The mass and spectral samples agree, the quadratic angular flux vanishes, and its nonzero integrated shear is exactly balanced by an opposite ordinary magnetic endpoint increment through \eqref{linear}. That pure pulse does not solve the stronger endpoint-matched problem: the electric--magnetic overlap and compensation in Theorem~\ref{main} are what turn the ambiguity into purely null memory.

The result does not depend on an angular truncation of the measurements. It does depend on finitely many predetermined frequencies away from zero and on allowing arbitrary smooth compact time profiles, not a fixed parametric template. As frequencies approach zero the legal amplitude in the construction may shrink, so no uniform count exponent or adaptive-observation theorem follows. Observation at zero frequency would already give the integrated shear, and a continuum of exact frequencies determines a compact profile by analytic uniqueness. Observing the full integrated magnetic angular flux in addition to endpoints would distinguish our pair by the balance law.

The two end regions are nonradiative, not necessarily stationary; the common final mass can be angle dependent and produce a common electric angular-aspect drift through \eqref{angular}. The leading radial gauge and trace constraints are consistent with smooth trace-free $C$ (in vacuum $U_A=-D^B C_{AB}/2$, $\beta_1=-C^2/32$, and the next angular coefficient has trace part $C^2h_{AB}/4$ and zero trace-free part \cite[eqs.~(5), (9)--(10)]{fn}). This does not establish a globally regular vacuum development, a stationary-to-stationary solution, or realization under additional spatial-infinity matching conditions. No conclusion about binary-merger waveforms or detector performance is claimed. Under the stated constraints, the mathematical ambiguity is a missing integrated nonlinear magnetic flux, not a hidden corrected endpoint charge.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation. Human checking and understanding cover some, but not all, parts of the work; comprehensive human verification is not claimed.

\end{document}